\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}
\hypersetup{pdftitle={Constant separation from a prescribed map into a tree},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\st}{st}

\begin{document}

\title[Constant separation in trees]{Constant separation from a prescribed map into a tree}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 27, 2026}
\thanks{\textbf{AI disclosure.} This paper, including all proofs, was generated entirely by AI under the contributor's supervision.
OpenAI Codex was used for research, writing and proof review.}

\begin{abstract}
    Given a map into a metric tree, how far can a second continuous map stay from it at every point?
    For a piecewise linear map on a finite graph we express the optimal separation by assigning leaves to edges.
    One optimal assignment realizes every constant distance up to the maximum.
    When the source is a tree, we find the optimum and the labels in $O(NM)$ time for trees with $N$ and $M$ vertices after subdivision.
    For arbitrary source graphs we prove a dichotomy for fixed simplicial targets.
    Caterpillars admit a linear-time algorithm, while deciding whether the separation is positive is NP-complete for every other tree.
    We also characterize local connectedness of a compact metric space by attainment of the optimal separation for all Lipschitz maps into the unit triod.
\end{abstract}

\maketitle

\section{Introduction}

Let $X$ be a nonempty compact space and let $(T,d)$ be a finite tree with positive edge lengths and the induced path metric.
For a continuous map $p:X\to T$ put
\begin{equation}\label{eq:D}
    D(p)=\sup_{q\in C(X,T)}\min_{z\in X}d(p(z),q(z)).
\end{equation}
We ask how far a second map can stay from $p$ at every point of $X$.
Neither map is required to be onto.
By compactness, $D(p)=0$ if and only if $p$ has a coincidence with every continuous map from $X$ into $T$.
Such maps are called \emph{universal}, or \emph{coincidence producing} \cite{Schirmer,Marsh}.

Consider a triod $T$ with centre $o$ and leaves $A,B,C$ at distance one from $o$.
Then $D(\mathrm{id}_T)=0$.
Indeed, if $q(o)\ne o$, project $q$ onto the arm containing $q(o)$ and restrict the resulting map to that arm.
It has a fixed point different from $o$, which is also a fixed point of $q$.

Now let $p$ trace the same tree on a circle, visiting successively
$$
    A,\ o,\ B,\ o,\ C,\ o,\ A
$$
and moving linearly between successive vertices.
Here $D(p)=1$.
On the part of the circle from $A$ to $B$ take $q(z)$ one unit along the arc from $p(z)$ towards $C$.
On the next two parts use $A$ and $B$, respectively, in place of $C$.
At each change of leaf the two prescriptions give $o$.
At the three visits to $o$ they give $C,A,B$, respectively, and no point of $T$ is farther than one from $o$.
Thus replacing a map on a tree by a traversal of the tree can change the answer.
A map on the tree must take a single value at the common endpoint of the three arms.

The construction on the triod suggests labelling the edges of a graph by leaves of the target tree.
By a graph we mean its geometric realization.
We allow disconnected graphs and isolated vertices.
Fix subdivisions for which $p$ takes vertices to vertices and maps each edge linearly onto an edge or collapses it to a vertex.
First subdivide $X$ at the endpoints of the linear pieces and insert the images of all vertices, including isolated ones, as vertices of $T$.
Then subdivide each nonconstant piece at the preimages of the vertices of $T$.

Write $L$ for the set of leaves of $T$, with the convention that the only point of a one-point tree is a leaf.
Assign a leaf $\ell_e\in L$ to each edge $e$ of $X$ and a separate leaf to each isolated vertex.
For $x\in V(X)$ denote by $H_x(\ell)$ the smallest subtree containing the leaves assigned to the edges incident with $x$.
For an isolated vertex take the singleton consisting of its assigned leaf.

\begin{theorem}\label{th:leaves}
    Let $p:X\to T$ be a piecewise linear map from a nonempty finite graph into a finite tree, with subdivisions as above.
    Then
    \begin{equation}\label{eq:leaves}
        D(p)=\max_{\ell}\min_{x\in V(X)}d\bigl(p(x),H_x(\ell)\bigr).
    \end{equation}
    For every $0\le r\le D(p)$ there is a piecewise linear map $q_r:X\to T$ such that
    \begin{equation}\label{eq:level}
        d(p(z),q_r(z))=r\qquad (z\in X).
    \end{equation}
    A single maximizing assignment in \eqref{eq:leaves} works for all these values of $r$.
\end{theorem}

For a tree domain, the maxima needed to evaluate \eqref{eq:leaves} can be computed by following common initial segments of arcs in the target tree.

\begin{theorem}\label{th:time}
    If $X$ is a tree, $D(p)$ and a maximizing assignment in \eqref{eq:leaves} can be found in $O(NM)$ operations and $O(NM)$ space, where $N=|V(X)|$ and $M=|V(T)|$ in the given subdivisions.
\end{theorem}

We count additions and comparisons of lengths and operations on vertex and edge indices.
The bound concerns the subdivided input and does not include the bit cost of arithmetic.

There is a different tractability criterion when we fix the target and allow cycles in the domain.
A \emph{caterpillar} is a tree in which deleting all leaves once leaves a path, a single vertex or the empty graph.
Equivalently, no vertex has three neighbours of degree at least two.
Write $P(p)=|V(X)|+|E(X)|$ for the size of the source graph.

\begin{theorem}\label{th:dichotomy}
    Let $p:X\to T$ be a simplicial map of a nonempty finite graph to a finite tree.
    \begin{enumerate}
        \item If $T$ is a caterpillar, we can compute $D(p)$ and a maximizing assignment in \eqref{eq:leaves} in $O(P(p)M\log(2M))$ operations and $O(P(p)M)$ space.
        For fixed $T$ the time is linear in $P(p)$.
        \item For every fixed tree $T$ which is not a caterpillar, deciding whether $D(p)>0$ is NP-complete, even for surjections from connected bipartite graphs with no collapsed edge.
        For the tree with three arms of two unit edges each, the hard instances have $D(p)\in\{0,1\}$.
    \end{enumerate}
\end{theorem}

Thus deciding universality in the second case is coNP-complete.
The subdivision in this statement matters.
The triod with one edge per arm is a caterpillar, and subdividing each arm once gives the smallest target in the second case.
In Section~\ref{sec:hard} we relate the reduction to the connected components of the space of maps avoiding $p$.

Finally we ask when the supremum in \eqref{eq:D} is attained without a piecewise linearity assumption.
We use the same definition for a compact real tree, that is, a compact metric space in which any two distinct points are joined by a unique arc and that arc is isometric to an interval.
Write $Y$ for the triod with three arms of length one.
In the next theorem we use this single target to test a property of the domain.

\begin{theorem}\label{th:lc}
    For a nonempty compact metric space $X$ the following are equivalent.
    \begin{enumerate}
        \item $X$ is locally connected.
        \item For every compact real tree $T$ and every continuous map $p:X\to T$, the set of all $q\in C(X,T)$ for which $d(p(\cdot),q(\cdot))$ is constant is compact in the uniform metric.
        \item For every Lipschitz map $p:X\to Y$, the supremum in \eqref{eq:D} is attained.
    \end{enumerate}
    Under these conditions, for each $p$ as in part~2 there is a family $(q_r)_{0\leq r\leq D(p)}$ with $q_0=p$ and
    $$
        d(q_r(z),q_t(z))=|r-t|\qquad(z\in X,\ 0\leq r,t\leq D(p)).
    $$
\end{theorem}

For Lipschitz $p$ on a compact length space the realizing maps have the same optimal Lipschitz constant as $p$.
Indeed, maps at constant distance into a real tree give the same length on every path (Proposition~\ref{pr:length}).

\subsection*{Related work}
For a prescribed motion, Filtser, Goswami, Mitchell and Polishchuk \cite[Theorem~15]{Filtser} give a linear-time algorithm for maximizing geodesic separation from a repeated depth-first traversal of a plane tree.
Their Theorem~17 concerns a prescribed polygonal route and a second path in a geometric graph with Euclidean distance.
A different use of compatibility along edges occurs in the work of Akitaya et al.\ \cite[Section~3.1 and Lemma~11]{Akitaya} on distances between embedded graphs.
There the possible positions of a vertex are components of the part of a graph inside a ball.
In our problem the relevant components are those of the complement of an open ball in $T$.

A constant distance also occurs in the theory of span.
For a map $p$ on a compact metric space, Lelek \cite[Theorem~2.1]{Lelek} realizes each value up to the span by a continuum of pairs $(x,y)$ with equal coordinate projections on which $d(p(x),p(y))$ is constant.
In \eqref{eq:level} we require a continuous choice of a point of $T$ for every $z\in X$.

Schirmer \cite[Lemma~5]{Schirmer} considered simplicial surjections onto combinatorial trees.
She obtained a condition on vertex assignments by assuming that each closed vertex star maps onto the corresponding closed star.
Marsh \cite[Theorem~1]{Marsh} proved that a map between trees is universal if its restriction to a subtree is a $u$-mapping onto the target.
Eberhart and Fugate \cite{Eberhart} studied the characterization of universal maps between trees.
Our criterion in Corollary~\ref{cor:universal} allows a finite simplicial complex as the source and follows from the quantitative formula on its one-skeleton.

The target distinction in Theorem~\ref{th:dichotomy} also occurs in the classification of list homomorphisms to reflexive graphs by Feder and Hell \cite[Corollary~2.4 and Theorem~2.5]{FeHe1998}.
In that problem arbitrary lists are prescribed at vertices and adjacent vertices must be sent to equal or adjacent vertices.
Among trees with loops at all vertices, the interval graphs in their polynomial case are exactly the caterpillars.
Indeed, one can represent a spine by successively overlapping intervals, each with a private subinterval for its pendant leaves.
In a subdivided triod the intervals of the three intermediate vertices would be disjoint and meet the central interval.
The middle one would be contained in the central interval and could have no private leaf.
In our problem the input is a single simplicial map.
The available directions are determined by this map, and an exchange of the ends of an edge would create a coincidence in its interior.
We prove the two parts directly, including the weighted optimum in the first case and a reduction preserving the number of choices in the second.

\section{Separation on a graph}

Denote by $[s,t]$ the unique arc in $T$ joining $s$ and $t$, with $[s,s]=\{s\}$.
For $d(s,a)\ge r$ let $J_r(s,a)$ be the point of $[s,a]$ at distance $r$ from $s$.
The common initial segment of $[s,a]$ and $[s,b]$ has length
\begin{equation}\label{eq:height}
    h_s(a,b)=d(s,[a,b])
    =\tfrac12\bigl(d(s,a)+d(s,b)-d(a,b)\bigr).
\end{equation}
Indeed, its last point is the point of $[a,b]$ nearest to $s$.

Fix $r>0$ and put $A_s=\{w\in T:d(s,w)\ge r\}$.
Every component $C$ of $A_s$ contains a leaf of $T$ and exactly one point $b_s(C)$ at distance $r$ from $s$.
To see this, take $w\in C$ and extend $[s,w]$ to a leaf.
Both that leaf and $J_r(s,w)$ belong to $C$.
The arc between any two distinct points at distance $r$ from $s$ meets the open ball of radius $r$ about $s$, whereas a connected subset of a tree contains the arc between any two of its points.
In particular, $J_r(s,w)=b_s(C)$ for every $w\in C$.

\begin{lemma}\label{lem:edge}
    Let $xy$ be an edge of $X$, $s=p(x)$ and $t=p(y)$.
    Let $C$ and $D$ be components of $A_s$ and $A_t$, respectively.
    There exists a continuous map $q:xy\to T$ with
    $$
        q(x)\in C,\qquad q(y)\in D,\qquad
        d(p(z),q(z))\ge r\quad(z\in xy)
    $$
    if and only if $C$ and $D$ contain a common leaf.
    This is equivalent to their containing a common vertex of the fixed subdivision of $T$.
    In this case one of the components contains the other.
\end{lemma}

\begin{proof}
    When $s=t$, the image of the edge has to lie in a single component of $A_s$, and for $C=D$ the constant map with value $b_s(C)$ suffices.

    Assume that $s\ne t$ and let $T_s,T_t$ be the two subtrees left on deleting the open edge from $s$ to $t$, named according to the endpoint they contain.
    Suppose first that $q$ exists.
    For each interior point $z$ of $xy$ the point $p(z)$ separates $T$ into two components.
    Hence exactly one of the equalities
    $$
        \begin{aligned}
            d(t,q(z))&=d(t,p(z))+d(p(z),q(z)),\\
            d(s,q(z))&=d(s,p(z))+d(p(z),q(z))
        \end{aligned}
    $$
    holds.
    Each equality defines a relatively closed subset of the open edge.
    By connectedness one of them holds throughout the open edge and hence also at both endpoints.
    Interchanging $x$ and $y$ if necessary, suppose it is the first.
    Then $q(x)\in T_s$ and $q(xy)\subset A_t$, so $q(x)\in D$.
    Since $C$ avoids $s$, it lies in $T_s$.
    For every $w\in C$ we have $d(t,w)=d(t,s)+d(s,w)\ge r$.
    It follows that $C\subseteq D$, and any leaf in $C$ belongs to both components.

    Conversely, suppose that $C$ and $D$ contain a common vertex.
    It lies, say, in $T_s$, since $[s,t]$ is a single edge.
    As before, $C\subseteq T_s$ and $C\subseteq D$.
    Choose a leaf $a\in C$.
    The edge $[s,t]$ lies on $[a,t]$, and $d(p(z),a)\ge d(s,a)\ge r$ throughout $xy$.
    The formula
    \begin{equation}\label{eq:shift}
        q(z)=J_r(p(z),a)
    \end{equation}
    subtracts $r$ from the distance coordinate measured from $a$ on this arc.
    It defines a piecewise linear map with endpoint values $b_s(C)$ and $b_t(D)$ and with constant separation $r$.
\end{proof}

\begin{remark}
    A nonempty intersection of the components is insufficient.
    For the identity on the single edge $[0,1]$ and $r=1/2$ the two components at the endpoints are $[1/2,1]$ and $[0,1/2]$.
    Their only common point is interior to the edge.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{th:leaves}]
    Suppose that $d(p(z),q(z))\ge r>0$ on $X$.
    For every vertex $x$ let $C_x$ be the component of $A_{p(x)}$ containing $q(x)$.
    By Lemma~\ref{lem:edge} we may assign to each edge $xy$ a leaf in $C_x\cap C_y$.
    At an isolated vertex $x$ choose a leaf in $C_x$.
    Since $C_x$ is a subtree, $H_x(\ell)\subseteq C_x$.
    Hence every term in the minimum in \eqref{eq:leaves} is at least $r$.
    This proves the upper bound for $D(p)$.

    Conversely, take an assignment for which the minimum is at least $r>0$.
    At each vertex $x$ the connected set $H_x(\ell)$ is contained in a single component $C_x$ of $A_{p(x)}$.
    On an edge $e$ define $q_r$ by \eqref{eq:shift} with $a=\ell_e$.
    The same distance-coordinate argument applies to any common leaf of the two components, and on a collapsed edge the formula gives a constant map.
    All edges incident with $x$ give the same value $b_{p(x)}(C_x)$.
    Use this value also at isolated vertices.
    The resulting map is piecewise linear and satisfies \eqref{eq:level}.

    There are finitely many assignments.
    Taking a maximizing one gives the required maps at every positive level up to and including the maximum.
    For $r=0$ take $q_0=p$.
    This also covers a one-point target.
\end{proof}

The minimum in \eqref{eq:leaves} is a distance between vertices of $T$, since each $H_x(\ell)$ is a union of closed edges or a single vertex.
Thus $D(p)$ is one of these finitely many distances.
A realization of the constant distance may require a further subdivision.
For example, take $T=[0,3]$ with vertices $0,1,3$ and let $p$ map a single edge linearly onto $[1,3]$.
Any map avoiding $p$ must lie below $p$ throughout the edge, so $D(p)\le1$.
Equality holds for $q=p-1$, and constant separation one forces $q$ to take the value $2$ at the endpoint mapped to $3$.

For the question of universality it is useful to label vertices instead of edges.
The following formula uses the same fixed subdivisions as Theorem~\ref{th:leaves}.

\begin{proposition}\label{pr:vertices}
    For an assignment $a:V(X)\to V(T)$ put
    $$
        B_{xy}(a)=\max\{d(p(x),[a_x,a_y]),d(p(y),[a_x,a_y])\}
        \qquad (xy\in E(X)).
    $$
    With the convention $\min\varnothing=+\infty$ we have
    \begin{equation}\label{eq:vertices}
        D(p)=\max_a\min\left\{
            \min_{x\in V(X)}d(p(x),a_x),\quad
            \min_{xy\in E(X)}B_{xy}(a)
        \right\}.
    \end{equation}
    The maximum is unchanged if all $a_x$ are required to be leaves.
\end{proposition}

\begin{proof}
    Given a map at separation at least $r>0$, take the components $C_x$ as in the preceding proof and choose a leaf $a_x$ in each $C_x$.
    On every edge $xy$ one of $C_x,C_y$ contains the other by Lemma~\ref{lem:edge}.
    The larger component contains $[a_x,a_y]$, whence $B_{xy}(a)\ge r$.

    Conversely, suppose both minima in \eqref{eq:vertices} are at least $r>0$.
    Let $C_x$ be the component of $A_{p(x)}$ containing $a_x$.
    If $d(p(x),[a_x,a_y])\ge r$, then the entire arc belongs to $C_x$.
    Thus $a_y$ is a common vertex of $C_x$ and $C_y$.
    The other case follows by interchanging $x$ and $y$.
    Lemma~\ref{lem:edge} gives a common leaf on each edge, and the proof of Theorem~\ref{th:leaves} gives a map at distance $r$.
\end{proof}

\section{Computing the maximum for a tree domain}

We prove Theorem~\ref{th:time}.
For each edge of the source tree we shall compute a table indexed by the leaves of the target.
The point is to calculate all entries of a table in two traversals of $T$.

Root $X$ at a vertex $o$ and denote by $Y_x$ the children of $x$.
For $a\in L$ let $F_x(a)$ be the largest minimum in \eqref{eq:leaves} on the subtree rooted at $x$, with the edge from its parent labelled $a$.
Only the endpoint $x$ of this extra edge is included in the minimum.
At $o$ we add a fictitious label $a$ to the labels of its incident edges.
If $X$ consists of $o$ alone, $a$ is its isolated vertex label.
For $s=p(x)$ put
\begin{equation}\label{eq:transition}
    G_{xy}(a)=\max_{b\in L}\min\{F_y(b),h_s(a,b)\}
    \qquad (y\in Y_x).
\end{equation}
We claim that
\begin{equation}\label{eq:rec}
    F_x(a)=\min\left\{d(s,a),\ \min_{y\in Y_x}G_{xy}(a)\right\},
    \qquad
    D(p)=\max_{a\in L}F_o(a).
\end{equation}

Indeed, a level $0\le r\le d(s,a)$ can be attained in the subtree at $x$ if and only if for every child $y$ we can choose a label $b$ on $xy$ such that
$$
    F_y(b)\ge r,\qquad h_s(a,b)\ge r.
$$
The second inequality says that the arcs from $s$ towards $a$ and $b$ agree for the first $r$ units.
Thus all the chosen arcs agree for that length, which is precisely the condition on the hull at $x$.
The remaining choices in the subtrees are independent.
At a vertex without children this gives $F_x(a)=d(s,a)$.
At the root, repeating any actual incident label leaves its hull unchanged, proving the second equality in \eqref{eq:rec}.

To compute \eqref{eq:transition} for a fixed pair $x,y$, root $T$ at $s$.
In a traversal from the descendants to the root, compute
$$
    A(w)=\max\{F_y(b):b\in L,\ w\in[s,b]\}
    \qquad(w\in V(T)),
$$
retaining a maximizing leaf at each vertex.
The leaves in this definition are those of the original unrooted tree.
In particular, if $s\in L$, its own value $F_y(s)$ is included in $A(s)$.
We have
\begin{equation}\label{eq:linear}
    G_{xy}(a)=
    \max_{w\in[s,a]\cap V(T)}\min\{d(s,w),A(w)\}.
\end{equation}
For each $b$ take the last common vertex $w$ of $[s,a]$ and $[s,b]$.
Then $d(s,w)=h_s(a,b)$ and $A(w)\ge F_y(b)$, giving one inequality.
Conversely, if $w\in[s,a]$ and $b$ realizes $A(w)$, then $h_s(a,b)\ge d(s,w)$.
This proves \eqref{eq:linear} and shows that a leaf retained at a maximizing $w$ realizes \eqref{eq:transition}.

A traversal from $s$ towards the leaves now gives all the maxima in \eqref{eq:linear} by keeping the largest value encountered on the current path and its associated leaf.
Each pair $x,y$ costs $O(M)$ operations, and there are $N-1$ such pairs.
The distances and minima in \eqref{eq:rec} take a further $O(NM)$ operations in total.
After maximizing at $o$, we recover the edge labels in one traversal of $X$ from the root, using one stored choice for each pair $x,y$ and each $a\in L$.
The tables occupy $O(NM)$ space.
The recovered labels and \eqref{eq:shift} describe an optimal map.
This proves Theorem~\ref{th:time}.

\section{The one-skeleton and universal maps}

Let $X$ now be a nonempty finite simplicial complex, identified with its geometric realization, and let $G=X^{(1)}$ include all its vertices.
We use the given triangulation throughout this section.

\begin{proposition}\label{pr:skeleton}
    If $p:X\to T$ is simplicial, then $D(p)=D(p|_G)$.
    More precisely, every continuous $q_G:G\to T$ at constant distance $r$ from $p|_G$ has a unique continuous extension to $X$ at constant distance $r$ from $p$.
\end{proposition}

\begin{proof}
    The case $r=0$ is immediate.
    Fix $r>0$ and a map $q_G$ as in the statement.
    On each edge collapsed by $p$, the image under $q_G$ lies in a single sphere of $T$.
    Such a sphere is finite, so $q_G$ is constant on that edge.

    On an edge mapped onto $[s,t]$, the argument of Lemma~\ref{lem:edge} shows, after exchanging the endpoints if necessary, that
    $$
        d(t,q_G(z))=d(t,p(z))+r
    $$
    along the entire edge.
    The left side varies strictly monotonically, hence $q_G$ is injective there and its image is the arc between its endpoint values.
    Distance from $t$ is monotone on this arc, so the point of the arc nearest to $t$ is an endpoint.
    Distances along the arc are therefore absolute differences of distances from $t$.
    It follows that $q_G$, as a function of $p(z)$, is the isometry of $[s,t]$ onto that arc determined by the two endpoint values.

    On a simplex $\sigma$ the image of $p$ is either a vertex or one edge of $T$.
    Vertices of $\sigma$ with the same image under $p$ have the same image under $q_G$, since any two of them span a collapsed edge.
    For a vertex image extend $q_G$ constantly over $\sigma$.
    For an edge image all edges of $\sigma$ joining the two groups of vertices determine the same isometry of that image onto an arc in $T$.
    Compose this isometry with $p$ on $\sigma$.
    This preserves the distance $r$ since every value of $p$ on $\sigma$ occurs on one such edge.
    On a common face the constructions agree, being determined by the values at one vertex if the face is collapsed and at two vertices with distinct images otherwise.
    This gives the desired continuous extension.

    For uniqueness observe that each nonempty fibre of $p$ in a simplex is convex and meets $G$.
    Every extension at distance $r$ sends the fibre into a finite sphere and hence is constant on it.
    Its value there is prescribed by $q_G$.

    Restriction gives $D(p)\le D(p|_G)$.
    Applying Theorem~\ref{th:leaves} at $r=D(p|_G)$ and extending the resulting map proves the reverse inequality.
\end{proof}

We can now characterize the vanishing of \eqref{eq:D} by the conclusion of Schirmer's lemma.
Write $[u,u]=\{u\}$ also for a vertex $u$.

\begin{corollary}\label{cor:universal}
    A simplicial map $p:X\to T$ is universal if and only if for every assignment $a:V(X)\to V(T)$ there are equal or adjacent vertices $x,y$ of $X$ such that
    \begin{equation}\label{eq:schirmer}
        [p(x),p(y)]\subseteq [a_x,a_y].
    \end{equation}
    If $p$ is not universal, there is a simplicial map $q:X\to T$ on the same triangulations such that $q(z)\ne p(z)$ for every $z\in X$.
\end{corollary}

\begin{proof}
    Apply Proposition~\ref{pr:vertices} to $p|_G$ and use Proposition~\ref{pr:skeleton}.
    For a fixed assignment the first minimum in \eqref{eq:vertices} vanishes precisely when $p(x)=a_x$ for some $x$.
    This is \eqref{eq:schirmer} with $x=y$.
    An edge gives $B_{xy}(a)=0$ exactly when both $p(x)$ and $p(y)$ lie on $[a_x,a_y]$, which is equivalent to \eqref{eq:schirmer}.
    This proves the equivalence.

    Suppose that $p$ is not universal.
    Give the edges of $T$ unit length, which does not affect the existence of coincidences.
    The positive value in \eqref{eq:leaves} for $p|_G$ is then an integer.
    Apply the construction of Theorem~\ref{th:leaves} with $r=1$, including the choice at each isolated vertex.
    Vertices go to vertices and every noncollapsed edge is shifted onto one full edge.
    The extension in Proposition~\ref{pr:skeleton} is affine on each simplex in the corresponding edge coordinate, hence simplicial.
\end{proof}

In Schirmer's lemma the assignment $a$ is arbitrary, as in Corollary~\ref{cor:universal}.
The additional hypothesis $p(\st x)=\st p(x)$ on closed stars is not necessary for universality.
For instance, map the successive vertices of a path onto the path with vertices $0,1,2$ by the sequence $0,1,0,1,2$.
The second vertex fails the star condition, while the last two edges map homeomorphically onto the target.
Restriction to those edges gives a coincidence by the intermediate value theorem.
For a test of coincidence of two given simplicial maps between graphs see Banič, Kennedy and Minc \cite[Observation~4.6]{Banic}.

\section{Caterpillar targets}\label{sec:cat}

We prove the first part of Theorem~\ref{th:dichotomy}.
The following order of the leaves turns each constraint on a hull into constraints at cuts of a linearly ordered set.
List the leaves $a_1,\ldots,a_k$ in order of their attachment to the path of nonleaf vertices, breaking ties arbitrarily.
For trees with at most two vertices use either order.

Fix $s\in V(T)$.
When reading this list at $s$, temporarily delete $s$ itself if it is a leaf.
For a cut before position $j$, $2\le j\le k$, let $c_s(j)$ be the height \eqref{eq:height} at $s$ of the last remaining leaf to the left and the first remaining leaf to the right, with value zero if one side is empty.
We keep the original indices.

\begin{lemma}\label{lem:cuts}
    If $i<l$ and $a_i,a_l\ne s$, then
    $$
        h_s(a_i,a_l)=\min_{i<j\le l}c_s(j).
    $$
\end{lemma}

\begin{proof}
    For every $r>0$ the leaves in each component of $A_s$ form an interval of the shortened list.
    Indeed, consider the point of that component at distance $r$ from $s$.
    Let $e$ be the last edge traversed, in whole or in part, on the arc from $s$ to this point.
    The leaves of $T$ in the component are exactly those on the side of $e$ opposite $s$.
    A spine edge gives an initial or final interval.
    A pendant edge gives a singleton or, if $s$ is the corresponding leaf, the entire shortened list.

    The inequality $h_s(a_i,a_l)\ge r$ means that the two leaves lie in the same component of $A_s$.
    By the interval property this holds exactly when every consecutive pair in the shortened list between them lies in one component.
    Across the deleted index the same pair is tested twice.
    This proves the identity by varying $r$.
\end{proof}

For caterpillars we obtain a dual formula for $D(p)$ as the smallest possible maximum weight along a directed path.
Use one variable $e$ for each edge of $X$ and one for each isolated vertex, incident only with that vertex.
Its value $i_e$ is the index of the chosen leaf.
Make nodes $(e,j)$, $1\le j\le k+1$, representing the assertions $i_e\ge j$.
Identify all nodes with $j=1$ to form the source $S$ and those with $j=k+1$ to form the sink $Z$.
Insert the following arcs.
\begin{enumerate}
    \item For every $e$ and $1\le j\le k$ insert $(e,j+1)\to(e,j)$ of weight zero.
    \item For each vertex $x$, put $s=p(x)$.
    For every incident $e$ and $1\le j\le k$ insert $(e,j)\to(e,j+1)$ of weight $d(s,a_j)$.
    \item At $x$ arrange the incident variables in any list.
    For each consecutive pair $e,f$ in this list and each $2\le j\le k$, join $(e,j)$ and $(f,j)$ in both directions with weight $c_s(j)$.
\end{enumerate}
Then, writing $\omega$ for the arc weights, we have
\begin{equation}\label{eq:dual}
    D(p)=\min_{\pi:S\to Z}\ \max_{b\in\pi}\omega(b).
\end{equation}

Indeed, for a proposed level $r>0$, keep just the arcs of weight \emph{strictly less} than $r$ and read them as implications.
An assignment attaining at least $r$ respects all these implications.
The second family excludes a leaf too close to $p(x)$, and the third forbids a cut separating two incident labels when its height is too small, by Lemma~\ref{lem:cuts}.
Since $S$ is true and $Z$ false, there is no path from $S$ to $Z$.

Conversely, if there is no such path, make exactly the nodes reachable from $S$ true.
The first family gives a nonempty proper initial segment for each variable, whose last true index we take as $i_e$.
By the second family all chosen leaves are at distance at least $r$ from each corresponding $s$.
For any two incident variables with distinct labels, each cut between their indices has height at least $r$.
Otherwise the third family would force agreement at that cut along the entire list at $x$.
Thus every pair of incident leaves lies in the same component of $A_s$ by Lemma~\ref{lem:cuts}.
This places their hull in $A_s$ and proves feasibility.
A path from $S$ to $Z$ exists in the full graph by the second family.
The strict threshold convention now gives \eqref{eq:dual}, including the case of value zero.

There are $O(P(p)M)$ nodes and arcs.
For each $x$ one traversal of $T$ gives the distances from $s=p(x)$.
For a tree with at least three vertices one can compute every height directly on the spine.
If $\rho$ denotes projection onto the spine, for distinct leaves $a,b$ other than $s$ we have
$$
    h_s(a,b)=d(s,\rho(s))+d(\rho(s),[\rho(a),\rho(b)]).
$$
This follows since the path from $s$ to $[a,b]$ first reaches the spine.
The nearest spine vertex is determined by the order of the three projections, so we obtain each height by a single distance lookup.
Finding the leaves on the two sides of a cut requires skipping at most one deleted index.
For a tree of at most two vertices all cut weights are zero.

The arc weights are distances between vertices, with at most $M^2$ distinct values.
One can sort the distances from each distinct $p(x)$ to all vertices in a single list of size at most $P(p)M$ and at most $M^2$.
All the cut weights occur in this list, since the nearest point of $[a,b]$ to $s$ is a vertex.
Binary search with a reachability test at each step gives the stated time and space bounds.
A final test recovers a maximizing choice at a positive optimum, and at zero any choice works.

\section{Directions and the complexity of avoiding a map}\label{sec:hard}

For a given simplicial map the existence of a coincidence-free map is independent of the edge lengths.
In this section give each edge of $T$ length one.
We first describe the space
$$
    \mathcal A(p)=\{q\in C(X,T):q(z)\ne p(z)\text{ for every }z\in X\}
$$
with the uniform metric.
For a simplicial $p$, a direction at $x\in V(X)$ is a neighbour $u_x$ of $p(x)$ in $T$.

\begin{proposition}\label{pr:directions}
    Let $p:X\to T$ be a simplicial map of a finite graph.
    The connected components of $\mathcal A(p)$ are in bijection with the choices of directions satisfying the following rules on each edge $xy$.
    \begin{enumerate}
        \item If $p(x)=p(y)$, then $u_x=u_y$.
        \item If $p(x)\ne p(y)$, then exactly one of
        $$
            u_x=p(y),\qquad u_y=p(x)
        $$
        holds.
    \end{enumerate}
    Each component is contractible and contains exactly one map at constant distance one from $p$.
\end{proposition}

\begin{proof}
    Given $q\in\mathcal A(p)$, let $u_x$ specify the component of $T\setminus\{p(x)\}$ containing $q(x)$.
    The first rule follows by connectedness.
    On an edge mapped onto $[s,t]$, $s=p(x)$ and $t=p(y)$, the side of $p(z)$ occupied by $q(z)$ is constant along the open edge, as in Lemma~\ref{lem:edge}.
    If it is the side towards $s$, then $u_x\ne t$ and $u_y=s$.
    The other side gives $u_x=t$ and $u_y\ne s$.

    Conversely, map each $x$ to $u_x$ and extend linearly on every edge.
    For example, when $u_x\ne t$ and $u_y=s$, the arc from $u_x$ to $t$ consists of the consecutive edges $[u_x,s]$ and $[s,t]$.
    The linear extension follows the first edge while $p$ follows the second, at constant distance one.
    The other cases are immediate.
    The argument on an edge in Proposition~\ref{pr:skeleton} proves uniqueness for the given directions.

    The direction assignment is locally constant on $\mathcal A(p)$.
    Any two maps giving the same directions lie on the same side of $p(z)$ at every $z$, by the edge argument.
    The arc between their values therefore avoids $p(z)$ at every $z$.
    Pointwise interpolation along these arcs stays in $\mathcal A(p)$.
    This interpolation is continuous in the uniform metric, since the point at a specified fraction of an arc depends continuously on the endpoints and the fraction, uniformly on the compact parameter space.
    Interpolating to the map at distance one contracts each fibre of the direction assignment.
\end{proof}

We give a reduction in which even the number of connected components is specified.
Let $T_*$ have centre $o$ and the three paths
$$
    o,\ m_i,\ l_i\qquad(i=1,2,3).
$$

\begin{proposition}\label{pr:reduction}
    From any connected simple graph $G$ with at least one edge we can construct in linear time a connected bipartite graph $X$ and a simplicial surjection $p:X\to T_*$ with no collapsed edge such that
    $$
        \#\pi_0\mathcal A(p)
        =\#\{\text{proper three-colourings of }G\}.
    $$
    Moreover $D(p)$ is one if $G$ is three-colourable and zero otherwise.
\end{proposition}

\begin{proof}
    Call a vertex over $o$ a centre and give it colour $i$ when its direction is $m_i$.
    We use two operations, always introducing fresh internal vertices.
    \begin{enumerate}
        \item An $i$-link between two centres is a path of length two with middle vertex over $m_i$.
        By Proposition~\ref{pr:directions}, the centres must agree on whether their colour is $i$.
        If both have colour $i$, the middle direction is $l_i$, and otherwise it is $o$.
        \item To exclude colour $i$ at a centre, attach there a path of length two with successive new vertices over $m_i,l_i$.
        The last direction is necessarily $m_i$, forcing the middle direction to be $o$.
        This excludes precisely colour $i$ at the centre.
    \end{enumerate}
    Both operations give unique extensions for the allowed endpoint colours.

    Introduce a centre for each vertex of $G$.
    For each edge, order its ends arbitrarily and call the corresponding centres $a,b$.
    For each cyclic permutation $(i,j,k)$ of $(1,2,3)$, add three new centres $u,v,w$ and link successive centres with the indicated indices.
    $$
        a\ \overset{i}{\text{---}}\ u\
        \overset{j}{\text{---}}\ v\
        \overset{k}{\text{---}}\ w\
        \overset{i}{\text{---}}\ b.
    $$
    Exclude $k$ at $u$ and $i$ at $v$.
    Writing $c$ for the colour function, the first two links give
    $$
        (c(u),c(v))=
        \begin{cases}
            (i,k),&c(a)=i,\\
            (j,j),&c(a)\ne i.
        \end{cases}
    $$
    Thus $w$ must have colour $k$ exactly when $c(a)=i$, and colour $i$ exactly when $c(b)=i$.
    Both requirements can be met unless $c(a)=c(b)=i$.
    If neither endpoint has colour $i$, the only possible colour at $w$ is $j$.
    In every allowed case the extension is unique.
    Using all three permutations enforces $c(a)\ne c(b)$ and proves the counting assertion.

    The construction uses a constant number of vertices per edge, preserves connectedness and maps onto every arm, including its last edge.
    Bipartiteness follows by pulling back the bipartition of $T_*$.
    Finally, at any original centre the incident edges lead to all three $m_i$.
    Positive separation in \eqref{eq:leaves} requires all incident leaves there to agree, say with $l_i$.
    At a neighbour over $m_i$ this bounds the separation by one.
    Proposition~\ref{pr:directions} gives the matching lower bound whenever a colouring exists.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:dichotomy}]
    Membership in NP follows from the certificate of Proposition~\ref{pr:directions}.
    Three-colourability is NP-complete \cite[Theorem~2.1]{GaJoSt1976}.
    One may require a connected graph with at least one edge by joining components by bridges and adding a pendant edge if needed.
    Permuting colours separately on successive components preserves colourability.
    Proposition~\ref{pr:reduction} therefore gives the assertion for $T_*$.

    Every noncaterpillar contains a copy of $T_*$, obtained by taking three nonleaf neighbours of a vertex and extending each arm one more edge.
    To pass from $T_*$ to $T$, at each vertex $x$ of the constructed $X$ attach fresh copies of all branches of $T$ leaving $T_*$ at $p(x)$, identifying their roots with $x$.
    Extend $p$ by the identity on the copies.
    A direction at $x$ into an added branch would force successive directions away from the root, which is impossible at a leaf.
    Any old direction extends uniquely, with all new vertices pointing to their parents.
    Thus the number of components is preserved, and the map is still onto with no collapsed edge.
    Since $T$ is fixed the construction is linear.
\end{proof}

For a fixed \emph{topological} finite tree, if the input may use subdivisions of the target, the distinction is simply between paths and trees with a branch point.
Indeed, one subdivision of each incident edge at a branch point suffices for the hard case.
For a path every subdivision remains a caterpillar.

\section{Attainment and local connectedness}\label{sec:lc}

For an arbitrary continuous map $p:X\to T$ write $\mathcal E(p)$ for the set in part~2 of Theorem~\ref{th:lc}.
All arcs and distances in this section are in a compact real tree unless otherwise indicated.
The point $J_r(s,a)$ varies continuously with $(s,a,r)$ for $0\le r\le d(s,a)$.
Indeed, compactness gives subsequential limits, and the two distances $r$ from $s$ and $d(s,a)-r$ from $a$ determine the limit uniquely.

\begin{proof}[Proof of Theorem~\ref{th:lc}]
    Suppose first that $X$ is locally connected.
    We show that $\mathcal E(p)$ is equicontinuous.
    Take a connected neighbourhood $U$ on which the diameter of $p(U)$ is less than $\varepsilon$.
    For $q\in\mathcal E(p)$ let $r$ be its distance from $p$.
    If $r\le\varepsilon$, then $\operatorname{diam}q(U)\le3\varepsilon$ by the triangle inequality.
    Otherwise fix $x\in U$ and put $s=p(x)$.
    The connected set $q(U)$ lies outside the open ball about $s$ of radius $r-\varepsilon$ and within distance $r+\varepsilon$ of $s$.
    For any two of its points the arc between them is in $q(U)$.
    The nearest point of this arc to $s$ is therefore at distance at least $r-\varepsilon$.
    Formula~\eqref{eq:height}, valid also in a real tree, bounds the length of the arc by $4\varepsilon$.
    Such neighbourhoods exist at every point.
    The set $\mathcal E(p)$ is closed in the uniform metric, so Arzel\`a--Ascoli proves compactness.

    For any $q\in C(X,T)$ with minimum separation $r$, the map
    $$
        z\mapsto J_r(p(z),q(z))
    $$
    belongs to $\mathcal E(p)$.
    Hence if $\mathcal E(p)$ is compact, maximizing the distance at one fixed point of $X$ over $\mathcal E(p)$ gives $D(p)$.
    For a maximizer $q_*$ of constant separation $D(p)$ take $q_r(z)=J_r(p(z),q_*(z))$.
    These points lie on one arc for each $z$, proving the last assertion as well as the implication from part~2 to part~3.

    For the converse suppose $X$ is not locally connected, and denote its metric by $\rho$.
    Some component of an open set $U$ is not open.
    Choose a point $x$ of that component which is not interior to it, and choose $R>0$ with $F=\overline B_\rho(x,R)\subset U$.
    The component of $x$ in $F$ is not a neighbourhood of $x$, since it is contained in the chosen component of $U$.

    We need disjoint relatively clopen sets $V_n\subset F$ missing $x$ with points $x_n\in V_n$ tending to $x$.
    To see their existence, let $C_j$ consist of the points reachable from $x$ in $F$ by finite chains of steps less than $1/j$.
    Each $C_j$ is relatively clopen and the sets decrease to the component of $x$.
    Indeed, they contain that component.
    If their intersection were disconnected, it could be covered by two relatively open sets at positive distance from one another, both meeting the intersection.
    By compactness $C_j$ would eventually lie in their union, contradicting chain connectivity.
    Starting with $C_{j_1}=C_1$, take $x_n\in C_{j_n}$ outside the component with $\rho(x,x_n)<R/(4n)$, and choose $j_{n+1}>j_n$ with $x_n\notin C_{j_{n+1}}$.
    Then $V_n=C_{j_n}\setminus C_{j_{n+1}}$ works.

    Denote the centre of $Y$ by $o$ and the point at depth $h$ on arm $i$ by $y_i(h)$.
    Let $i_n$ cycle through $1,2,3$ and choose
    $$
        0<\delta_n\le \min\{1/n,\operatorname{dist}_\rho(V_n,F\setminus V_n)\}.
    $$
    Define $f:F\to Y$ by $f(z)=y_{i_n}(\delta_n)$ on $V_n$ and $f(z)=o$ elsewhere.
    The distance bound gives $\operatorname{Lip}(f)\le2$, even for two different sets $V_n$.

    Put $t=\rho(x,z)/R$.
    On $t\le1/2$ take $p(z)$ on $[o,f(z)]$ at fraction $1-2t$ of its length measured from $o$.
    For $t\ge1/2$ put
    $$
        p(z)=y_3\bigl(\min\{2t-1,1\}\bigr).
    $$
    This is Lipschitz.
    Indeed, radial scaling by a fixed fraction is nonexpansive on $Y$, and varying the fraction changes the image by at most the change of fraction.
    Across the interface the two distances to $o$ sum to at most twice the difference of the two parameters $t$.

    We have $D(p)\le1$ because $p(x)=o$.
    To attain at least $1-\varepsilon$ for $0<\varepsilon<1$, choose $N$ so that $\delta_n<\varepsilon$ for $n>N$.
    On $F$ choose an arm $b(z)$ equal to $2$ on the finitely many $V_n$ with $n\le N$ and $i_n=1$, and equal to $1$ elsewhere.
    This choice is continuous on $F$.
    Use the map
    $$
        q(z)=
        \begin{cases}
            y_{b(z)}(1),&t\le1/2,\\
            y_{b(z)}(2-2t),&1/2\le t\le1,\\
            o,&t\ge1.
        \end{cases}
    $$
    It is continuous, including at the boundary of $F$.
    In the inner region the chosen arm differs from $i_n$ on each of the first $N$ sets.
    On the remaining sets $p(z)$ has depth less than $\varepsilon$, so the distance is at least $1-\varepsilon$ throughout.
    In the outer region the distance is exactly one, since $b$ never takes the value $3$.
    Thus $D(p)=1$.

    If a continuous $q$ attained this value, $q(x)$ would be a leaf, say on arm $i$.
    For all large $n$ with $i_n=i$, both $q(x_n)$ and $p(x_n)$ would lie on that arm, with $p(x_n)$ strictly between $o$ and the leaf.
    Their distance would be less than one, a contradiction.
\end{proof}

The same constant-distance constraint which gave isometries on edges in Proposition~\ref{pr:skeleton} determines lengths on arbitrary paths.

\begin{proposition}\label{pr:length}
    Suppose $p,q:X\to T$ are continuous and $d(p(z),q(z))$ is constant.
    For every continuous path $\gamma:[0,1]\to X$,
    $$
        \operatorname{length}(p\circ\gamma)=\operatorname{length}(q\circ\gamma),
    $$
    allowing infinite lengths.
    In particular, if $X$ is a length space, $p$ and $q$ have the same optimal Lipschitz constant.
\end{proposition}

\begin{proof}
    For any path in a real tree its length equals the total variation of its distance to any fixed point $w$.
    One inequality follows from the triangle inequality.
    For the other, refine each partition interval at a time when the path visits the point nearest $w$ on the arc between its endpoint values.
    Such a time exists by connectedness.
    The two changes of distance in absolute value then sum to the distance between the endpoint values.

    For a positive constant separation, at any fixed time take $w$ to be the midpoint between the two image points.
    On a neighbourhood of this time the two paths remain in distinct components of $T\setminus\{w\}$, so their distances to $w$ have constant sum.
    Their variations on each closed subinterval of this neighbourhood are equal.
    A finite partition subordinate to these neighbourhoods gives equality of the lengths.
    Zero separation is immediate.
    In a length space take paths with lengths arbitrarily close to the distance between their endpoints, and apply the equality in both directions.
\end{proof}

\end{document}